\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=26mm,bottom=25mm,headheight=15pt,headsep=6mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage{amsmath,amssymb,amsthm,fancyhdr,xcolor,tikz}
\usetikzlibrary{arrows.meta}
\usepackage[unicode=true,colorlinks=true,bookmarksopen=true]{hyperref}
\definecolor{coal}{HTML}{242424}
\definecolor{slate}{HTML}{494949}
\hypersetup{pdftitle={Enforcing linear rank in an unrestricted binary channel},
pdfauthor={Mack Grenfell},
pdfsubject={Information theory. Arguments developed by OpenAI Codex agents, checked and written up by Claude Opus 5.6, under Mack Grenfell's direction. No human mathematical review or peer review.},
linkcolor=coal,citecolor=coal,urlcolor=coal}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}{-3ex plus -1ex minus -.2ex}{1.3ex plus .2ex}{\normalfont\Large\bfseries\color{coal}}}
\makeatother
\newtheoremstyle{article}{8pt}{8pt}{\itshape}{}{\color{coal}\bfseries}{.}{.5em}{}
\theoremstyle{article}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\topic}[1]{\par\medskip\noindent{\color{coal}\bfseries #1.}\enspace}
\newcommand{\F}{\mathbb F}
\newcommand{\LL}{\mathcal L}
\newcommand{\C}{\mathcal C}
\newcommand{\M}{\mathcal M}
\newcommand{\eps}{\varepsilon}
\newcommand{\Csum}{C_{\mathrm{sum}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\hexa}[1]{\href{https://hexagonmath.org/#1}{hexagon:#1}}
\begin{document}
\thispagestyle{first}
\begingroup\setlength{\parindent}{0pt}
{\fontsize{23}{27}\selectfont\bfseries Enforcing linear rank in an\\
unrestricted binary channel\par}
\vspace{9pt}
{\color{slate}Mack Grenfell\hfill v1.0.0 \enspace 2 January 2027\par}
\vspace{14pt}
\small\textbf{Abstract.}
Several users share a noiseless channel that adds bits modulo two, and
each receiver hears its own user together with a specified set of
others. Codes may be arbitrary functions. Nonlinear codes can beat
linear ones in related network problems. We build acyclic networks in
which they cannot, and whose best total rate is any prescribed integer
combination of dimensions of binary subspaces, maximised over all
arrangements, plus a known integer. The identity is exact at every block
length with zero error and also holds for capacity with vanishing error.
For each number of subspaces, one further network has the whole closed cone
of binary linear ranks, cut off at total rank one, as an affine image of its
sum-optimal rates, with a linear stability bound. The proof repeats single users so that any
departure from a uniform law on a subspace costs more than it can gain,
using the entropic form of Marton's conjecture proved by Gowers, Green,
Manners and Tao. The channel adds modulo two, and nothing here applies to
Gaussian channels.\par
\endgroup

\section{Results}\label{results}
\topic{The channel}
Let $G$ be a finite loopless directed graph whose vertices are users.
Write $I_j=\{i:i\to j\}$. At each use user $j$ sends one bit $x_j$, and
its receiver sees
\begin{equation}\label{channel}
  w_j=x_j+\sum_{i\in I_j}x_i\qquad\text{in }\F_2 .
\end{equation}
There is no noise. Each user has its own independent uniform message and
knows no other. There is no feedback, no relay and no constraint on any
individual rate. Encoders and decoders are arbitrary functions on
blocks, possibly randomised. Let $\C(G)$ be the closed set of rate
vectors, in bits per use, achievable with error probability tending to
zero, and $\Csum(G)=\max_{d\in\C(G)}\sum_j d_j$.

\topic{The rank region}
Fix labels $[n]=\{1,\dots,n\}$. For subspaces $V_1,\dots,V_n$ of
$\F_2^m$ and nonempty $S\subseteq[n]$ put
\[
   r_V(S)=\dim\sum_{i\in S}V_i .
\]
Let $\LL_n\subset[0,1]^{2^n-1}$ be the closure of the vectors $r_V/m$
over all $m\ge1$ and all such arrangements. This is the closed cone
spanned by binary rank vectors, cut off by $r([n])\le1$ (Section~\ref{region}).
For integers $c_S$, one for each nonempty $S\subseteq[n]$, write
\[
   F(r)=\sum_S c_S\,r(S),\qquad
   L=\max_{i}\sum_{S\ni i}|c_S| .
\]

\begin{theorem}[A prescribed combination of ranks]\label{main}
Let $n\ge1$. From the integers $c_S$ one can construct an acyclic graph $G_F$, with
directed paths of at most $n$ edges, and an integer $Q$, such that
\begin{equation}\label{cap}
     \Csum(G_F)=Q+\max_{r\in\LL_n}F(r).
\end{equation}
Moreover, for every block length $m\ge1$ the largest possible product of
the message set sizes at zero error is exactly
\begin{equation}\label{finite}
     2^{\,Qm+\max F(r_V)},
\end{equation}
where the maximum is over subspaces $V_1,\dots,V_n$ of\/ $\F_2^m$. A linear
code attains it.
\end{theorem}

\noindent The construction takes
\begin{equation}\label{Q}
 R=\max(2,12L),\qquad Q=nR+\sum_S\max(-c_S,0).
\end{equation}
Any larger integer $R$ works too. The users are described in
Section~\ref{graphs}. One graph can serve
all $F$ if users may have different weights, and for equal weights it
carries the whole region $\LL_n$.

\begin{theorem}[One graph for each $n$]\label{face}
For each $n\ge1$ there is an explicit acyclic graph $G_n$ with
$n2^{n-1}+2^n+2n-1$ users and the following properties. One user
$s_S$ is designated for each nonempty $S\subseteq[n]$. Put
$Q_n=2^n+n-1$.
\begin{enumerate}
\item[(a)] For all integers $c_S$ there are positive integer weights $w_j$
and an integer $Q_w$, both explicit, with
\[
 \max_{d\in\C(G_n)}\sum_jw_jd_j=Q_w+\max_{r\in\LL_n}F(r).
\]
\item[(b)] $\Csum(G_n)=Q_n$. If $d\in\C(G_n)$ has $\sum_jd_j\ge Q_n-\eps$
then the vector $(1-d_{s_S})_S$ is within $6\eps$ of $\LL_n$ in
the maximum norm.
\item[(c)] The sum-optimal rates project exactly onto the rank region:
\[
 \Bigl\{(1-d_{s_S})_S:\ d\in\C(G_n),\ \sum_jd_j=Q_n\Bigr\}=\LL_n .
\]
Every sum-optimal rate vector is a limit of rates of zero-error linear
codes.
\end{enumerate}
For a zero-error code of length $m$ whose rates have sum $Q_n-\eps$, the
vector in (b) is within $6\eps$ of $r_V/m$ for some subspaces
$V_i$ of\/ $\F_2^m$ itself.
\end{theorem}

\topic{An example}
Ingleton's inequality \cite{Ingleton} says that for four subspaces
\[
 r(1)+r(2)+r(34)+r(123)+r(124)\le r(12)+r(13)+r(14)+r(23)+r(24).
\]
Joint entropies of general random variables can violate it
\cite[\S1]{DFZ}. Let $F$ be the left side minus the right. Here $L=6$,
$R=72$ and $Q=293$, and $G_F$ has 591 users. Since $F\le0$ on ranks,
with equality at zero, $\Csum(G_F)=293$ bits per use. No code of any kind does better. Every linear
rank inequality over $\F_2$ becomes, in the same way, an exact statement
about unrestricted codes on one channel.

\topic{What is special to this channel}
Addition is modulo two in \eqref{channel}. In a Gaussian channel with the
same pattern of unit gains, signals add as real numbers. The
subspaces here would have to be replaced by objects of a different kind,
and the theorems say nothing about that case. Section~\ref{primes}
treats addition over other finite fields, where the characteristic
changes the answer.

\topic{Provenance}
OpenAI Codex agents developed the arguments. Claude Opus 5.6 checked
them, repaired gaps and wrote the paper, under Mack Grenfell's
direction. No person has checked the mathematics, and it has not been
peer reviewed.

\section{Background and method}\label{background}
\topic{Linear and nonlinear codes}
Dougherty, Freiling and Zeger \cite{Insuff} showed that linear codes do
not suffice for network coding. Blasiak, Kleinberg and Lubetzky
\cite{BKL} separated the two by a polynomial factor in index coding.
Jafar \cite{Jafar} related index coding to interference networks with
the topology above, with equivalence for linear schemes. Linear rank
inequalities bound linear capacities, and some depend on the characteristic
\cite{DFZchar,PM}. Chan and Grant \cite{CG} expressed network coding
regions by entropy functions, including the regions for linear codes. Nunley \cite{Nunley} turns a linear form into an index coding
rate, and the same graph gives the rank optimum when the codes are
required to be linear and the entropy optimum when they are not. In
those results linearity is an assumption on the code. Here it is a
consequence of near optimality. Ganz \cite{Ganz} extracts an abelian group from an index code
that meets a rate exactly, with no restriction on the code. We need a
version that survives a small loss, since capacity is a limit.

\topic{Additive combinatorics}
Körner and Marton \cite{KM} used a common linear code to recover a sum
modulo two from separate encodings. Stotz and Bölcskei \cite{SB} described
degrees of freedom of scalar Gaussian interference channels by
entropies of sums. The tool used here is Marton's conjecture. Abbe, Sandon,
Shashkov and Viazovska \cite{ASSV} applied it to Reed--Muller codes, and
\cite{Two} uses it to extract approximate linear maps in a two-user
channel. We found no earlier use of it to make
unrestricted capacities equal linear ones, and no earlier form of
Theorems~\ref{main} and~\ref{face}.

\topic{The idea}
Give label $i$ several users that transmit alone, and let $Y_i$ be the sum
of all signals with label $i$. Each lone user earns $H(X)$, and a matching
receiver elsewhere charges $H(Y_i)$. These cancel only if $X$ and $Y_i$
have the same entropy. Two independent variables with
$H(A+B)=H(A)=H(B)$ are uniform on cosets of one subspace. If equality is only approximate, we need the
error in replacing $Y_i$ by a uniform law on a subspace to be at most a
constant times the entropy lost. Then a fixed number of lone users pays for the
replacement at every block length. A bound that is linear in the
loss and independent of the dimension is precisely what the theorem of Gowers, Green, Manners and
Tao supplies.

\section{Replacing a sum by a subspace}\label{replace}
Entropies are in bits. For laws $A,B$ on $\F_2^m$ take independent
variables with these laws and put
\[
 d(A,B)=H(A+B)-\tfrac12H(A)-\tfrac12H(B).
\]
Write $U_V$ for the uniform law on a subspace $V$.

\begin{theorem}[Gowers, Green, Manners and Tao {\cite[Theorem~1.8]{GGMT}}]\label{pfr}
For every pair of random variables $A,B$ on $\F_2^m$ there is a subspace
$V$ with
\[
   d(A,U_V)+d(B,U_V)\le 11\,d(A,B).
\]
\end{theorem}

\noindent Liao \cite[Theorem~4]{Liao} lowers the constant to $10$. His
paper is a preprint. Its acknowledgements record a formal verification of
that theorem in Lean. With it, the same proofs give
$11$ in place of $12$ in \eqref{Q} and $\tfrac{11}2$ in place of $6$ in
Theorem~\ref{face}.

\begin{lemma}\label{close}
Let $Y$ be a sum of independent variables in $\F_2^m$, among them
$X_1,\dots,X_k$ with $k\ge2$, and let
$\delta=\frac1k\sum_{j=1}^k\bigl(H(Y)-H(X_j)\bigr)$. There is a subspace $V$
with $2d(Y,U_V)\le12\delta$.
\end{lemma}
\begin{proof}
Each $H(Y)-H(X_j)$ is nonnegative. Let $A,B$ be the two $X_j$ for which
it is smallest. Their two values have sum at most $2\delta$. Since
$H(A+B)\le H(Y)$,
\[
 d(A,B)\le\tfrac12(H(Y)-H(A))+\tfrac12(H(Y)-H(B))\le\delta .
\]
Take $V$ from Theorem~\ref{pfr} and $U$ of law $U_V$ independent of
everything. Write $Y=A+T$ with $T$ independent of $A$. Then
\[
 H(Y+U)-H(A+U)=I(T;A+T+U)\le I(T;A+T)=H(Y)-H(A),
\]
because $T$ and $A+T+U$ are conditionally independent given $A+T$.
Therefore
\[
 d(Y,U)\le H(A+U)+H(Y)-H(A)-\tfrac12H(Y)-\tfrac12H(U)
       =d(A,U)+\tfrac12\bigl(H(Y)-H(A)\bigr).
\]
The same holds with $B$. Adding,
$2d(Y,U)\le11\,d(A,B)+\tfrac12\cdot2\delta\le12\delta$.
\end{proof}

\begin{lemma}\label{swap}
If $D,Y,U$ are independent variables in $\F_2^m$ then
$|H(D+Y)-H(D+U)|\le2d(Y,U)$.
\end{lemma}
\begin{proof}
The pair $(D+U,Y+U)$ determines $D+Y$, since we add modulo two. Given $D$ and
$Y$ it still has entropy $H(U)$. Hence
\[
 H(D+Y)+H(U)\le H(D+U,Y+U)\le H(D+U)+H(Y+U),
\]
and $H(Y+U)-H(U)\le2H(Y+U)-H(Y)-H(U)=2d(Y,U)$ because $H(Y)\le H(Y+U)$.
Exchange $Y$ and $U$ for the other sign.
\end{proof}

\begin{lemma}\label{arrangement}
Let $Y_1,\dots,Y_n$ be independent variables in $\F_2^m$. Suppose each $Y_i$ is a sum of
independent terms as in Lemma~\ref{close}, with average $\delta_i$. Put
$h(S)=H(\sum_{i\in S}Y_i)$. There are subspaces $V_1,\dots,V_n$ of\/ $\F_2^m$ such that,
for every nonempty $S$ simultaneously,
\[
    |h(S)-r_V(S)|\le12\sum_{i\in S}\delta_i .
\]
\end{lemma}
\begin{proof}
Let $V_i$ come from Lemma~\ref{close} and take independent $U_i$
of laws $U_{V_i}$. In $\sum_{i\in S}Y_i$ replace the terms one at a time
by the $U_i$. Lemma~\ref{swap}, with $D$ the sum of the other current
terms, bounds each change by $2d(Y_i,U_i)\le12\delta_i$. The final sum
is uniform on $\sum_{i\in S}V_i$ and has entropy $r_V(S)$.
\end{proof}

\section{The graphs and the upper bound}\label{graphs}
\topic{Groups and sinks}
A \emph{group} on a nonempty set $S\subseteq[n]$ consists of one user for
each label in $S$, placed in increasing order of label, with an edge from
each user to every later one. A \emph{sink} on $S$ is a single user that hears every
group user whose label lies in $S$. There are no other edges. Different
groups do not hear one another, and nobody hears a sink. A path runs
through one group and possibly ends at a sink, so it has at most $n$
edges.

For $G_F$ take, for each nonempty $S$,
\[
 p_S=\max(c_S,0)+R\,\mathbf 1_{|S|=1}\ \text{groups on }S,\qquad
 q_S=\max(-c_S,0)+R\,\mathbf 1_{|S|=1}\ \text{sinks on }S .
\]
Thus $p_S-q_S=c_S$ and $\sum_Sq_S=Q$. When $|S|\ge2$ and $c_S=0$ there is
nothing on $S$. For $G_n$ take one group and one sink on each nonempty $S$,
and then one extra group and one extra sink on each singleton. The
designated user $s_S$ is the first sink on $S$. Figure~\ref{fig} shows $G_2$.
The number of users in $G_n$ is
$\sum_S|S|+n+(2^n-1)+n$, as stated in Theorem~\ref{face}.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>={Stealth[length=2mm]},
 u/.style={circle,draw=black,line width=.6pt,minimum size=5.2mm,inner sep=0pt,font=\small},
 s/.style={rectangle,draw=black,line width=.6pt,minimum width=13mm,minimum height=5.6mm,inner sep=1pt,font=\small},
 lab/.style={font=\small,inner sep=3pt}]
\node[u] (a) at (0,3.6) {1};\node[u] (b) at (0,2.7) {1};
\node[u] (c) at (0,1.8) {1};\node[u] (d) at (0,.9) {2};
\node[u] (e) at (0,0) {2};\node[u] (f) at (0,-.9) {2};
\draw[->,line width=.9pt] (c) -- (d);
\draw[slate,line width=.4pt,dashed,rounded corners=5pt] (-.48,.47) rectangle (.48,2.23);
\node[lab,anchor=east,text=slate] at (-.6,1.35) {group on $\{1,2\}$};
\node[lab,anchor=east,text=slate] at (-.6,3.15) {two groups on $\{1\}$};
\node[lab,anchor=east,text=slate] at (-.6,-.45) {two groups on $\{2\}$};
\node[lab] (Y1) at (3.3,2.7) {$Y_1$};\node[lab] (Y2) at (3.3,0) {$Y_2$};
\foreach \q in {a,b,c} \draw[slate,line width=.5pt] (\q) -- (Y1);
\foreach \q in {d,e,f} \draw[slate,line width=.5pt] (\q) -- (Y2);
\node[s] (p) at (6.9,3.5) {$\{1\}$};\node[s] (q) at (6.9,2.7) {$\{1\}$};
\node[s] (r) at (6.9,1.35) {$\{1,2\}$};
\node[s] (t) at (6.9,0) {$\{2\}$};\node[s] (v) at (6.9,-.8) {$\{2\}$};
\draw[->,line width=.6pt] (Y1) -- (p.west);\draw[->,line width=.6pt] (Y1) -- (q.west);
\draw[->,line width=.6pt] (Y1) -- (r.west);\draw[->,line width=.6pt] (Y2) -- (r.west);
\draw[->,line width=.6pt] (Y2) -- (t.west);\draw[->,line width=.6pt] (Y2) -- (v.west);
\node[lab,text=slate] at (6.9,4.3) {sinks};\node[lab,text=slate] at (0,4.3) {group users};
\end{tikzpicture}
\caption{The graph $G_2$, with eleven users. Circles carry the label of
a group user. $Y_1$ and $Y_2$ are not users. They abbreviate the sums of
the signals with each label, and an arrow from $Y_i$ means an edge from
each of the three users joined to it.}
\label{fig}
\end{figure}

\topic{Counting entropy}
Consider any graph built from groups and sinks. Let all users in a group
$g$ on $S_g$ have weight $a_g\ge0$ and let a sink $s$ on $S_s$ have weight
$b_s\ge0$. Take independent random vectors $X_j\in\F_2^m$, one for each
user, and let $W_j=X_j+\sum_{i\in I_j}X_i$. Write $w_j$ for the weight of user
$j$, so $w_j=a_g$ for $j$ in the group $g$ and $w_s=b_s$ for a sink $s$. Let $Y_i$ be the sum of the
$X_j$ over group users with label $i$, and $h(S)=H(\sum_{i\in S}Y_i)$.
The $Y_i$ are independent. For each label choose a set $D_i$ of at least
two groups on $\{i\}$, whose users send $X_g$, $g\in D_i$.

\begin{lemma}\label{count}
With $\rho_g=h(\{i\})-H(X_g)\ge0$ for $g\in D_i$,
\[
 \sum_jw_jI(X_j;W_j)\le\sum_ga_gh(S_g)+\sum_sb_s\bigl(m-h(S_s)\bigr)
    -\sum_{i}\sum_{g\in D_i}a_g\rho_g .
\]
In addition $\sum_{j\in g}I(X_j;W_j)\le h(S_g)$ for each group and
$I(X_s;W_s)\le m-h(S_s)$ for each sink.
\end{lemma}
\begin{proof}
We have $I(X_j;W_j)=H(W_j)-H(\sum_{i\in I_j}X_i)$. Within a group the
negative term for one user is the positive term for the previous one, so the sum
telescopes to $H(\sum_{j\in g}X_j)$. This is at most $h(S_g)$, since the
remaining parts of the $Y_i$, $i\in S_g$, are independent of it. For $g\in
D_i$ it equals $h(\{i\})-\rho_g$. A sink on $S$ hears
$\sum_{i\in S}Y_i$, and $H(W_s)\le m$.
\end{proof}

\begin{proposition}\label{upper}
For independent $X_j\in\F_2^m$ on $G_F$ there are subspaces
$V_1,\dots,V_n$ of\/ $\F_2^m$ with
$\sum_jI(X_j;W_j)\le Qm+F(r_V)$.
\end{proposition}
\begin{proof}
Use weights one and let $D_i$ consist of $R$ groups on $\{i\}$, with
average deficit $\delta_i$. By Lemma~\ref{count} the sum is at most
$Qm+F(h)-R\sum_i\delta_i$. Lemma~\ref{arrangement} gives $V$ with
\[
 F(h)-F(r_V)\le\sum_S|c_S|\cdot12\sum_{i\in S}\delta_i
   =12\sum_i\delta_i\sum_{S\ni i}|c_S|\le12L\sum_i\delta_i .
\]
Finally $R\ge12L$.
\end{proof}

\topic{From information to messages}
Suppose a code of length $m$ has message sets $\M_j$ and error
probabilities $P_j$, averaged over uniform independent messages and any
randomness independent of them. Some fixed choice of all the random seeds has
$\sum_jP_j$ no larger, so we may take encoders and decoders
deterministic, each $P_j$ being at most the original sum. At
zero error the chosen seeds also give zero error. Now $X_j$ is a function
of the message $M_j$, and
\begin{equation}\label{fano}
 \log|\M_j|=H(M_j)=I(M_j;W_j)+H(M_j\mid W_j)
        = I(X_j;W_j)+e_j .
\end{equation}
At zero error $e_j=0$. In general Fano's inequality gives
$e_j\le1+P_j\log|\M_j|$, and $I(X_j;W_j)\le m$ then gives
$\log|\M_j|\le(m+1)/(1-P_j)$. So $E=\sum_je_j$ is $o(m)$ along any
sequence with $m\to\infty$ and errors tending to zero.

With Proposition~\ref{upper} this proves the upper bounds in
Theorem~\ref{main}. At zero error
$\sum_j\log|\M_j|\le Qm+\max_VF(r_V)$. With vanishing error the sum of
the rates is at most $Q+\max_{\LL_n}F+o(1)$, since each $r_V/m$ lies in
$\LL_n$.

\section{Attainment and the single graph}\label{attain}
\begin{lemma}\label{code}
Take any graph built from groups and sinks, subspaces $V_1,\dots,V_n$ of\/
$\F_2^m$, and for each group an arbitrary order $\pi$ of its labels. There
is a linear zero-error code of length $m$ in which, with $r_V(\varnothing)=0$, a user labelled
$\pi_t$ sends $r_V(\{\pi_1,\dots,\pi_t\})-r_V(\{\pi_1,\dots,\pi_{t-1}\})$ bits
and a sink on $S$ sends $m-r_V(S)$ bits.
\end{lemma}
\begin{proof}
In a group, let the user labelled $\pi_t$ transmit on a complement
$C_{\pi_t}$ of $V_{\pi_t}\cap(V_{\pi_1}+\dots+V_{\pi_{t-1}})$ in
$V_{\pi_t}$. Its dimension is the stated number. By induction on $t$, the spaces
$C_{\pi_1},\dots,C_{\pi_t}$ are independent and span
$V_{\pi_1}+\dots+V_{\pi_t}$. Because all the spaces of the group are
independent, each receiver can read its own component from the sum of any
subset containing it. In particular it can do so in the order built into the
graph, which need not be $\pi$. A sink on $S$ transmits on a complement
of $\sum_{i\in S}V_i$ in $\F_2^m$. All the interference it hears lies in
$\sum_{i\in S}V_i$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
The upper bounds are proved. In Lemma~\ref{code} a group on $S$ sends $r_V(S)$
bits in total, so the whole code sends
$\sum_Sp_Sr_V(S)+\sum_Sq_S(m-r_V(S))=Qm+F(r_V)$ bits. Choosing the best
$V$ gives \eqref{finite}. Repeating such a code shows that
$Q+F(r_V)/m$ is at most $\Csum(G_F)$ for every $V$, and \eqref{cap} follows
by continuity of $F$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{face}(a)]
Let $R'=\max(1,6L)$ and write $x^+=\max(x,0)$. Give the
groups and sinks on $S$ with $|S|\ge2$ the weights $1+c_S^+$ and
$1+(-c_S)^+$. On $\{i\}$ give the first group weight $R'+c_{\{i\}}^+$, the
first sink weight $R'+(-c_{\{i\}})^+$, and the extra group and sink weight $R'$. All
are positive integers, and on each $S$ the group weights exceed the sink
weights by $c_S$. Let $Q_w$ be the sum of the sink weights and let $D_i$
be the two groups on $\{i\}$, with average deficit $\delta_i$. By
Lemmas~\ref{count} and~\ref{arrangement}
\[
 \sum_jw_jI(X_j;W_j)\le Q_wm+F(h)-2R'\sum_i\delta_i\le Q_wm+F(r_V).
\]
The rest is as for Theorem~\ref{main}. The formula also holds at zero
error for each fixed block length.
\end{proof}

\topic{Corollary for total rank one}
The cut-off $r([n])\le1$ can be replaced by $r([n])=1$. Put
$a=1+\sum_S|c_S|$ and $F'(r)=F(r)+a\,r([n])$. If $r\in\LL_n$ has
$t=r([n])>0$ then $r/t\in\LL_n$, since an arrangement may be placed in the span
of its spaces. There $F'(r/t)\ge1$, as all coordinates are at
most one. So $F'(r)=tF'(r/t)\le F'(r/t)$, and $F'(0)=0$. The
maximum of $F'$ over $\LL_n$ is thus attained with $r([n])=1$, where it is
$a$ plus the maximum of $F$ on that section.

\section{The sum-optimal rates}\label{optimal}
We prove parts (b) and (c) of Theorem~\ref{face}. All weights are now
one, so $\sum_Sc_Sr(S)=0$ and $Q_n$ is the number of sinks. Write
$\ell_S=\log|\M_{s_S}|$.

\begin{proof}[Proof of (b)]
Take a code of length $m$ with $\sum_j\log|\M_j|=(Q_n-\eps_m)m$. Let $D_i$ be the two groups on $\{i\}$, put $\Delta=\sum_i\delta_i$, and fix
a nonempty $S$. By \eqref{fano} and the separate bounds in
Lemma~\ref{count}, all users other than $s_S$ send at most
$Q_nm-(m-h(S))-2\Delta+E$ bits together. Put $\tau=m-h(S)-\ell_S$. Adding $\ell_S$, and applying
the same bounds to $s_S$ itself, we get
\begin{equation}\label{loss}
      \tau+2\Delta\le\eps_mm+E,\qquad \tau\ge-E .
\end{equation}
Since $|\tau|\le\tau+2E$, Lemma~\ref{arrangement} gives subspaces $V_i$,
the same for every $S$, with
\[
 |m-\ell_S-r_V(S)|\le|\tau|+12\Delta
   \le6(\tau+2\Delta)-5\tau+2E
   \le6\eps_mm+13E .
\]
At zero error $E=0$, which is the last claim of the theorem. In general
let $d\in\C(G_n)$ have $\sum_jd_j\ge Q_n-\eps$. Take codes with
$m\to\infty$, vanishing error and rates tending to $d$. Then
$E=o(m)$ and $\limsup\eps_m\le\eps$. Each $r_V/m$ lies in the compact set
$\LL_n$, and a limit point proves the bound. By \eqref{loss}, $\eps_m\ge-2E/m$, so $\Csum(G_n)\le Q_n$.
Lemma~\ref{code} gives equality.
\end{proof}

For (c) we describe the optimal rates completely. The next lemma is
one half of Edmonds' description of a base polytope \cite{Edmonds}, the half that
does not need submodularity.

\begin{lemma}\label{edmonds}
Let $f$ be a real function on the subsets of a nonempty finite set $S$, with $f(\varnothing)=0$.
Every $x\in\mathbb R^S$ with $x(T)\le f(T)$ for all $T\subseteq S$ and
$x(S)=f(S)$ is a convex combination of the vectors $x^\pi$, one for each
order $\pi$ of $S$, given by
$x^\pi_{\pi_t}=f(\{\pi_1,\dots,\pi_t\})-f(\{\pi_1,\dots,\pi_{t-1}\})$. Here
$x(T)=\sum_{k\in T}x_k$.
\end{lemma}
\begin{proof}
Otherwise some $\lambda\in\mathbb R^S$ has
$\lambda\cdot x>\lambda\cdot x^\pi$ for all $\pi$. Choose $\pi$ with
$\lambda_{\pi_1}\ge\dots\ge\lambda_{\pi_k}$ and put
$S_t=\{\pi_1,\dots,\pi_t\}$. Then
\[
 \lambda\cdot x=\sum_{t<k}(\lambda_{\pi_t}-\lambda_{\pi_{t+1}})x(S_t)
      +\lambda_{\pi_k}x(S)
 \le\sum_{t<k}(\lambda_{\pi_t}-\lambda_{\pi_{t+1}})f(S_t)+\lambda_{\pi_k}f(S)
 =\lambda\cdot x^\pi,
\]
a contradiction.
\end{proof}

\begin{proposition}\label{optimalrates}
A rate vector $d$ lies in $\C(G_n)$ and has $\sum_jd_j=Q_n$ if and only if, for some
$r\in\LL_n$, every sink on $S$ has rate $1-r(S)$, and in every group $g$ on $S$ the
rates $x_k$, $k\in S$, satisfy
\begin{equation}\label{split}
   \sum_{k\in S}x_k=r(S),\qquad \sum_{k\in T}x_k\le r(T)\quad(\varnothing\ne T\subseteq S).
\end{equation}
Each such $d$ is a limit of rates of zero-error linear codes.
\end{proposition}
\begin{proof}
Suppose first that $d\in\C(G_n)$ is sum-optimal, and take codes as in the proof of
(b), now with $\eps_m\to0$. By \eqref{loss}, $\Delta=o(m)$. Pass to a
subsequence on which $r_V/m$ converges, say to $r\in\LL_n$. Then
$h(S)/m\to r(S)$ for every $S$. In Lemma~\ref{count} each group total is at most
$h(S_g)$ and each sink is at most $m-h(S_s)$, and these bounds sum to
$Q_nm$. All of them are therefore met up to $o(m)$. Hence a
sink on $S$ has rate $1-r(S)$ and a group on $S$ has total rate $r(S)$.

For $T\subseteq S$ give every receiver in $T$ the signals of all the group
users outside $T$. This cannot decrease its information, because the
signals are independent: with $Z$ the collection of those outside $T$,
$I(X_k;W_k)\le I(X_k;W_k,Z)=I(X_k;W_k\mid Z)$. The right sides telescope over
$k\in T$ to $H(\sum_{k\in T}X_k)\le h(T)$. Divide by $m$ and use
\eqref{fano} to get \eqref{split}.

Conversely let $r$ and the group rates satisfy the conditions. Choose
arrangements $V^{(\nu)}$ in $\F_2^{m_\nu}$ with $r_{V^{(\nu)}}/m_\nu\to
r$. By
Lemma~\ref{edmonds} the rates in each group $g$ are
$\sum_\pi\lambda^g_\pi x^\pi$ for the function $r$ on subsets of $S_g$.
Approximate all the $\lambda^g$ by rational probabilities with a common
denominator $N$. Use $N$ consecutive blocks of length $m_\nu$ with the
same arrangement $V^{(\nu)}$. In each block every group uses
Lemma~\ref{code} with an order of its own, each order occurring with the
required frequency. These linear codes have zero error, their sinks have
rates $1-r_{V^{(\nu)}}(S)/m_\nu$, and their group rates converge to the given ones as
$\nu\to\infty$ and the rational approximations improve. The sum is $Q_n$
since each $r(S)$ enters once with each sign, and twice for singletons.
\end{proof}

\noindent Part (c) follows. The projection is contained in $\LL_n$ by the
proposition. Conversely, given $r\in\LL_n$, take arrangements with
$r_{V^{(\nu)}}/m_\nu\to r$ and the codes of Lemma~\ref{code}, with every
group in increasing order. Their rates have sum $Q_n$, and a limit point
$d\in\C(G_n)$ has $1-d_{s_S}=r(S)$ for every $S$.
This completes the proof of Theorem~\ref{face}.\hfill$\square$

\section{The rank region and approximation}\label{region}
\topic{The cone}
The set $\LL_n$ is convex. Given arrangements $V$ in $\F_2^m$ and $V'$ in
$\F_2^{m'}$ and positive integers $a,b$, the direct sum of $a$ copies of
the first and $b$ of the second has normalised rank vector
$\theta r_V/m+(1-\theta)r_{V'}/m'$ with $\theta=am/(am+bm')$. These $\theta$ run through all
rationals in $(0,1)$. Likewise a combination
$\sum_kt_kr_{V^k}$ with rational $t_k\ge0$ and total rank at most one is
$r_V/M$ for a direct sum $V$ of copies, placed in its own span inside
$\F_2^M$ with $M$ a common denominator of the $t_k$. So $\LL_n$ is the
set of points with $r([n])\le1$ in the closed cone generated by binary
rank vectors. Since $\LL_n$ is compact and convex, the maxima of the forms $F$ determine it.

\topic{Linear codes on a general graph}
The next formula holds for every graph, not just those above.

\begin{proposition}\label{linear}
Let $G$ have users $1,\dots,K$, and let $w_j\ge0$. The supremum of
$\sum_jw_jd_j$ over rates of zero-error linear codes over $\F_2$ is
\[
 \max_{r\in\LL_K}\sum_jw_j\bigl(r(I_j\cup\{j\})-r(I_j)\bigr),
 \qquad r(\varnothing)=0 .
\]
\end{proposition}
\begin{proof}
Let user $j$ send the vectors of a space $V_j\le\F_2^m$. Its receiver
decodes exactly when $V_j$ meets $N_j=\sum_{i\in I_j}V_i$ only in zero. Then
$\dim V_j=\dim(V_j+N_j)-\dim N_j$, which gives the upper
bound. Conversely start from any arrangement and let $C_j$ be a
complement of $V_j\cap N_j$ in $V_j$. Its dimension is
$\dim(V_j+N_j)-\dim N_j$. Replace all $V_j$ by $C_j$ at once. The
interference at $j$ can only shrink, so $C_j$ still meets it in zero.
\end{proof}

\topic{Three equivalent approximation problems}
Inputs are rational, and the output must be a rational number within a
given $\eps>0$ of the exact value. Consider the following tasks.
\begin{enumerate}
\item[(A)] Given $F$, approximate $\max_{\LL_n}F$.
\item[(B)] Given $G$ and $w\ge0$, approximate the linear optimum of
Proposition~\ref{linear}.
\item[(C)] Given $F$ with integer coefficients, approximate $\Csum(G_F)$ with unrestricted codes.
\end{enumerate}

\begin{corollary}\label{approx}
Each of (A), (B) and (C) can be solved by an algorithm with access to a
solver for any other. In particular, an algorithm that approximates
$\Csum(G)$ for every acyclic $G$, over arbitrary codes, would approximate
every maximum of a rational linear form over binary linear ranks.
\end{corollary}
\begin{proof}
By Proposition~\ref{linear}, (B) is a case of (A). Clearing denominators
reduces (A) to integer $F$. Theorem~\ref{main} then makes (A) and (C)
equivalent, as $Q$ is known. Its optimum is approached by linear codes, so the linear and
unrestricted optima of $G_F$ agree. Thus (A) also reduces to (B) on $G_F$
with equal weights.
\end{proof}

\noindent Listing arrangements gives lower bounds that converge to the
value in (A). We do not know an algorithm that says how close they are, and we
do not prove that none exists. The corollary is an equivalence and not an
impossibility result.

\topic{Consequences of recent preprints}
Two results on linear ranks transfer at once. Both rest on preprints
that have not been refereed, and nothing else in this paper uses them.

\begin{corollary}\label{consequences}
\begin{enumerate}
\item[(i)] Assume \cite[Theorem~3]{Sun}. For $n\ge11$ the region
$\C(G_n)$ is not semialgebraic. In particular it is not a polytope.
\item[(ii)] Assume \cite[Corollary~7]{Chen}. For some fixed $n$ no
algorithm decides, given positive integer weights $w$ and an integer $t$,
whether $\max_{d\in\C(G_n)}w\cdot d=t$.
\end{enumerate}
\end{corollary}
\begin{proof}
(i) Sun proves that the closed cone generated by rank vectors of $n\ge11$
subspaces over a fixed field is not semialgebraic. If $\C(G_n)$ were
semialgebraic, so would be its sum-optimal points and, by the
Tarski--Seidenberg theorem, their affine image $\LL_n$. The cone is
$\{tr:t\ge0,\ r\in\LL_n\}$, which would be semialgebraic too.

(ii) Chen proves that for some fixed $n$ no algorithm decides whether
$F\le0$ on all binary rank vectors, given integers $c_S$. This holds
exactly when $\max_{\LL_n}F=0$, as $0\in\LL_n$. By
Theorem~\ref{face}(a) it is the same as $\max w\cdot d=Q_w$, and $w$ and
$Q_w$ are computed from the $c_S$.
\end{proof}

\noindent Part (ii) concerns exact equality. It does not rule out
approximation. Undecidable exact comparisons for unrestricted codes over
fixed finite fields, with the graph as the input, are in \cite{Half}. Here the graph
is fixed and only the weights vary. Baker \cite{Baker} and Ganz \cite{GanzCone} also prove
undecidability results for linear rank inequalities, the latter for a fixed
number of subspaces, and Chen \cite{ChenImages} studies linear images of rank cones.

\section{Other finite fields}\label{primes}
Let $p$ be a prime and let \eqref{channel} be addition over $\F_p$. Measure
rates and entropies in units of $\log p$, and define $\LL_n^{(p)}$ by
subspaces of $\F_p^m$. The inverse theorem is now \cite[Theorem~1.3]{GGMTb},
with $d(A,B)=H(A-B)-\frac12H(A)-\frac12H(B)$. For $A,B$ in an abelian group of torsion
$p$ it gives a subgroup $V$ with
$d(A,U_V),\,d(B,U_V)\le\kappa_p\,d(A,B)$, where $\kappa_p$ depends only on $p$ and is at
most of order $p^3$. Subgroups of $\F_p^m$ are subspaces.

\begin{proposition}\label{odd}
Theorem~\ref{main} holds over $\F_p$ with $\LL_n^{(p)}$ in place of $\LL_n$, subspaces
of\/ $\F_p^m$ in \eqref{finite}, powers of $p$ instead of two, and any integer
$R\ge\max(2,(2\kappa_p+1)L)$.
\end{proposition}
\begin{proof}
We indicate each place where the sign matters. In Lemma~\ref{close} apply
the inverse theorem to $A$ and $-B$. Then
$d(A,-B)=H(A+B)-\frac12H(A)-\frac12H(B)\le\delta$ as before. As
$U_V$ is symmetric, $d(-B,U_V)=d(B,U_V)$, and all
distances to $U_V$ may be computed with sums. The data-processing step is
unchanged and gives $2d(Y,U)\le(2\kappa_p+1)\delta$. In
Lemma~\ref{swap}, for symmetric $U$, use the pair $(D+U,Y-U)$, whose sum is
$D+Y$. Given $D,Y$ it has entropy $H(U)$, and
$H(Y-U)=H(Y+U)$. For the other sign use $(D+Y,U-Y)$, whose sum is
$D+U$. Given $D,U$ it has entropy $H(Y)$, and
$H(U-Y)=H(Y+U)$. So the same bound holds. The remaining sections use only
dimensions, independence and the group law, with $2$ replaced by $p$.
\end{proof}

\noindent Theorem~\ref{face} carries over in the same way, with
$6$ replaced by $\max(1,\kappa_p+\frac12)$. Over a field with $q=p^e$
elements the channel sees only the additive group $\F_p^e$. A block of
length $m$ is then a block of length $em$ over $\F_p$, and in units of $\log q$ the
capacity formula again involves $\LL_n^{(p)}$.

\begin{corollary}\label{char}
There is an acyclic graph whose unrestricted sum capacity, in symbols per
use, is an integer $Q$ over $\F_3$ and at least $Q+\frac13$ over $\F_2$. There is
another for which it is an integer $Q$ over $\F_2$ and at least $Q+\frac13$ over
$\F_3$.
\end{corollary}
\begin{proof}
We use two linear rank inequalities of Dougherty, Freiling and Zeger on
seven subspaces $A,B,C,W,X,Y,Z$. Write $AB$ for $A+B$ and so on, let $H$ be
dimension, and put $H(A\,|\,B)=H(AB)-H(B)$ and $I=H(A)+H(B)+H(C)-H(ABC)$. In odd
characteristic \cite[Theorem~8.6]{DFZach}
\begin{align*}
 2H(A)+H(B)+2H(C)\le{}& H(W)+H(X)+H(Y)+H(Z)+2H(A\,|\,YZ)+H(B\,|\,XZ)\\
 &+2H(C\,|\,AX)+3H(X\,|\,WY)+3H(Z\,|\,WC)\\
 &+5H(W\,|\,AB)+5H(Y\,|\,BC)+5I ,
\intertext{and in characteristic two \cite[Theorem~8.8]{DFZach}}
 2H(A)+3H(B)+2H(C)\le{}& H(W)+H(X)+H(Y)+3H(Z)+2H(A\,|\,YZ)+3H(B\,|\,XZ)\\
 &+H(C\,|\,WZ)+H(C\,|\,WXY)+2H(W\,|\,AB)+4H(X\,|\,AC)\\
 &+3H(Y\,|\,BC)+6H(Z\,|\,ABC)+7I .
\end{align*}
In $\F_p^3$ let $A,B,C$ be the coordinate lines and let $W,X,Y,Z$ be spanned
by $(1,1,0)$, $(1,0,1)$, $(0,1,1)$ and $(1,1,1)$. For $p=2$ the first
inequality reads $5\le4$, since $W,X,Y$ lie in one plane and all the
conditional terms and $I$ vanish. For
$p=3$ the second reads $7\le6$. There $W,X,Y$ span the whole space, so
$H(C\,|\,WXY)=0$. These are the examples in \cite[Theorems~8.7 and~8.9]{DFZach}.

Let $F$ be the left side minus the right side of the first inequality. Its
maximum is $0$ on $\LL_7^{(3)}$ and at least $\frac13$ on
$\LL_7^{(2)}$. Construct $G_F$ with an $R$ large enough for both primes, so
that $Q$ is the same for both. Theorem~\ref{main} and
Proposition~\ref{odd} give the first graph. The second inequality gives the
other graph in the same way.
\end{proof}

\noindent A related inequality on eight subspaces for characteristic other
than three, \cite[Theorem~3.1]{DFZchar}, fails as printed. If $C$ and $X$ are the
same line and the other six spaces are zero, it reads $0\le-4$. Song and
Cao \cite[Supplementary Note~9]{SongCao} record the error. We do not use that inequality.

\section{Checks and open questions}\label{open}
The accompanying script uses the Python standard library. On random laws it
tests the conclusion of Lemma~\ref{close} on $\F_2^2$ and $\F_2^3$, its
data-processing step and Lemma~\ref{swap} on $\F_2^3$ and $\F_3^2$, and
Lemma~\ref{count} on graphs with two labels. It builds graphs $G_F$ for three labels
with the stated $R$ and verifies decoding at every receiver of sample linear
codes. For the weighted form of \eqref{finite} on $G_2$ it confirms the case
of block length two for all 27 forms with coefficients in $\{-1,0,1\}$, over
all codes, and it confirms the bound $6\eps$ over the same codes. These use the
full weights, so they say nothing about whether $12L$ is close to sharp. It also
checks the group splits, the formula of Proposition~\ref{linear} and the
numbers in the Ingleton example. For Corollary~\ref{char} it evaluates the two
examples, tests both inequalities on all arrangements in $\F_2^m$ and
$\F_3^m$ with $m\le2$, and tests each on samples in dimensions three to five over the field
where it should hold. These are consistency checks. They do not verify Theorem~\ref{pfr} or any
general step.

Three questions remain. Is there an algorithm for task (A)? How
small can $R$ be, and is any repetition of lone users needed for a given
$F$? Does the Gaussian channel with unit gains admit a similar
construction, with some class of structured inputs in place of
subspaces? The last would need an inverse theorem with a linear,
dimension-free bound suited to sums of real signals, and we
have no candidate.


\begin{thebibliography}{99}\fontsize{9.5}{11.4}\selectfont\raggedright\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}
\bibitem{ASSV} E. Abbe, C. Sandon, V. Shashkov and M. Viazovska,
Polynomial Freiman--Ruzsa, Reed--Muller codes and Shannon capacity,
preprint, 2024. \arxiv{2411.13493}.
\bibitem{Baker} D. C. Baker, Linear rank inequalities are undecidable over all
fields simultaneously, preprint, 2026. \hexa{2612.12750v1}.
\bibitem{BKL} A. Blasiak, R. Kleinberg and E. Lubetzky, Lexicographic
products and the power of non-linear network coding, in \emph{Proc. 52nd
IEEE Symposium on Foundations of Computer Science}, 2011, 609--618.
\arxiv{1108.2489}.
\bibitem{CG} T. H. Chan and A. Grant, Network coding capacity regions via
entropy functions, \emph{IEEE Trans. Inform. Theory} 60 (2014),
5347--5374. \arxiv{1201.1062}.
\bibitem{Chen} R. Chen, Undecidability of bag query containment and
unconditional linear information inequalities, preprint, 2026.
\arxiv{2612.24918}.
\bibitem{ChenImages} R. Chen, Universal linear images of entropy and rank
cones, preprint, 2026. \arxiv{2612.24922}.
\bibitem{Insuff} R. Dougherty, C. Freiling and K. Zeger, Insufficiency of
linear coding in network information flow, \emph{IEEE Trans. Inform.
Theory} 51 (2005), 2745--2759. \doi{10.1109/TIT.2005.851744}.
\bibitem{DFZ} R. Dougherty, C. Freiling and K. Zeger, Linear rank
inequalities on five or more variables, preprint, 2009. \arxiv{0910.0284}.
\bibitem{DFZach} R. Dougherty, C. Freiling and K. Zeger, Achievable rate
regions for network coding, \emph{IEEE Trans. Inform. Theory} 61 (2015),
2488--2509. \arxiv{1311.4601}. Theorem numbers refer to the arXiv version.
\bibitem{DFZchar} R. Dougherty, E. Freiling and K. Zeger,
Characteristic-dependent linear rank inequalities with applications to
network coding, \emph{IEEE Trans. Inform. Theory} 61 (2015), 2510--2530.
\arxiv{1401.2507}. Theorem numbers refer to the arXiv version.
\bibitem{Edmonds} J. Edmonds, Submodular functions, matroids, and certain
polyhedra (1970), reprinted in \emph{Combinatorial Optimization: Eureka,
You Shrink!}, Springer, 2003, 11--26. \doi{10.1007/3-540-36478-1_2}.
\bibitem{Ganz} D. Ganz, Finite attainment and prime spectra in index
coding, preprint, 2026. \hexa{2612.03101v1}.
\bibitem{GanzCone} D. Ganz, Universality and strict positivity in linear rank cones, preprint, 2026. \hexa{2612.03089v1}.
\bibitem{GGMT} W. T. Gowers, B. Green, F. Manners and T. Tao, On a
conjecture of Marton, \emph{Ann. of Math.} 201 (2025), 515--549.
\arxiv{2311.05762}. Theorem numbers refer to the arXiv version.
\bibitem{GGMTb} W. T. Gowers, B. Green, F. Manners and T. Tao, Marton's
conjecture in abelian groups with bounded torsion, \emph{Ann. Fac. Sci.
Toulouse Math.} 35 (2026), 1--33. \arxiv{2404.02244}. Theorem numbers
refer to the arXiv version.
\bibitem{Half} M. Grenfell, Scalar interference and the decision boundary
at half a degree of freedom, preprint, 2027.
\hexa{2701.00551v1},
\href{https://github.com/macklpgr/half-rate}{github.com/macklpgr/half-rate}.
\bibitem{Two} M. Grenfell, Noncomputable sum capacity of a deterministic Z-interference channel, preprint, 2027.
\hexa{2701.00543v1}.
\bibitem{Ingleton} A. W. Ingleton, Representation of matroids, in
\emph{Combinatorial Mathematics and its Applications}, Academic Press,
1971, 149--167.
\bibitem{Jafar} S. A. Jafar, Topological interference management through
index coding, \emph{IEEE Trans. Inform. Theory} 60 (2014), 529--568.
\arxiv{1301.3106}.
\bibitem{KM} J. Körner and K. Marton, How to encode the modulo-two sum of
binary sources, \emph{IEEE Trans. Inform. Theory} 25 (1979), 219--221.
\doi{10.1109/TIT.1979.1056022}.
\bibitem{Liao} J.-J. Liao, Improved exponent for Marton's conjecture in
$\mathbb F_2^n$, preprint, 2024. \arxiv{2404.09639}.
\bibitem{Nunley} J. Nunley, Polynomial-size index graphs for entropy
objectives, preprint, 2026. \hexa{2612.05511v2}.
\bibitem{PM} V. Peña-Macias and R. M. Saenz Lesmes, Char-$m$ networks and
the inverse function method for network coding, preprint, 2026.
\arxiv{2612.39092}.
\bibitem{SongCao} X. Song and R. Cao, Arithmetic of qudit dimensions governs
erasure correction on the Fano plane and stabilizer-state entanglement,
preprint, 2026. \arxiv{2610.18905}.
\bibitem{SB} D. Stotz and H. Bölcskei, Characterizing degrees of freedom
through additive combinatorics, \emph{IEEE Trans. Inform. Theory} 62
(2016), 6423--6435. \arxiv{1506.01866}.
\bibitem{Sun} H. Sun, Linear rank cones are not polyhedral, preprint,
2026. \arxiv{2612.07556}.
\end{thebibliography}
\end{document}